\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,hyperref}
\hypersetup{hidelinks,pdftitle={Simultaneous unit special values in the conductor-19 cubic tower},pdfauthor={requirebuzz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\title{Simultaneous unit special values in the conductor-\(19\) cubic tower}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let \(E=X_0(19)\), with the cusp at infinity as origin. We prove that, outside a single set of \(O(\sqrt{x})\) rational primes up to \(x\), the Gauss-normalized central values of every primitive Dirichlet twist of \(E\) of conductor \(3^i\), \(i\ge2\), are units at every place above \(p\). The argument reduces infinitely many conductors to finitely many nonzero integer norms for each value of \(v_3(p^2-1)\), using modular-symbol periodicity under explicit parabolic transformations. This result makes no ordinary-reduction hypothesis.
\end{abstract}

\section{Statement and normalization}
Let \(f\) be the normalized newform of \(E\), and choose real and imaginary N\'eron periods \(\Omega^+\), \(\Omega^-\) from the two integral period lattices. We use the convention \(\tau(\rho)=\sum_{a\bmod m}\rho(a)e^{2\pi ia/m}\) for the Gauss sum of a primitive character of conductor \(m\).
\begin{theorem}\label{thm:units}
Put
\[
 B(\psi)=
 \frac{\tau(\psi^{-1})\,L(E,\psi,1)}{\Omega^{\psi(-1)}}.
\]
There is a set \(P\) of rational primes such that all \(B(\psi)\), for every primitive \(\psi\) of conductor \(3^i\) with \(i\ge2\), are units at every prime above \(p\) whenever \(p\in P\). The complement of \(P\) has
\[
 \#\{p\le x:p\notin P\}\ll \sqrt{x}.
\]
In particular \(P\) has relative natural density \(1\) among the primes.
\end{theorem}

Here \(L(E,\psi,s)\) is the Dirichlet twist of the modular \(L\)-function, so its Fourier coefficients are \(a_n\psi(n)\). We can disregard \(p=2,3,19\) throughout. A Manin-symbol path indexed by \((c:d)\in\mathbf P^1(\F_{19})\) is \(g0\longrightarrow g\infty\), where \(g\in\mathrm{SL}_2(\Z)\) has bottom row \((c,d)\) modulo 19. Write \(M_\epsilon(c,d)\) for the following integral primitive vectors, ordered by \((0:1),\dots,(18:1),(1:0)\):
\[
\begin{array}{c|rrrrrrrrrr}
+&-2&0&-6&-6&-3&3&6&0&0&6\\
-&0&0&0&0&-1&-1&0&0&0&0\\ \hline
+&6&0&0&6&3&-3&-6&-6&0&2\\
-&0&0&0&0&1&1&0&0&0&0
\end{array}
\]
They satisfy the two Manin relations, the sign relation and one Hecke relation:
\begin{align*}
 M(c,d)+M(d,-c)&=0,\\
 M(c,d)+M(d,-c-d)+M(-c-d,c)&=0,\\
 M(-c,d)&=\epsilon M(c,d),\\
 3M(0,1)&=M(2,1).
\end{align*}
The last relation follows from \(a_2(E)=0\): on \(0\to\infty\), the three Hecke paths are two copies of \(0\to\infty\) and \(1/2\to\infty\), and \(M(2,1)\) is the path \(0\to1/2\). The relation matrix for each sign has rank \(19\) modulo 5, as reproduced in the appendix, and hence rank \(19\) over \(\Q\).

These vectors differ from the true signed modular symbols divided by the corresponding periods by rational factors which are \(p\)-adic units for \(p\nmid 2\cdot3\cdot19\). Indeed, the pullback of the N\'eron differential is \(2\pi i f(z)\,dz\) up to a \(p\)-unit: at the smooth infinity cusp of the good integral model, the parameter is \(q\), and the integral cotangent generator has unit leading coefficient there. The two cusps are \(0,\infty\); the relative homology is generated by the absolute homology and \(0\to\infty\). The last relation shows that three times this extra period is an absolute period, since \(0\) and \(1/2\) are equivalent cusps. The integral signed lattice differs from the projected absolute lattice only by an index dividing two. Conversely each absolute signed period is an integer combination of projected Manin symbols. These statements show integrality and primitivity at each such \(p\), and the one-dimensional kernel and the displayed primitive vectors give the asserted unit factors (one per sign).

Write \(S_\epsilon(a,b)\) for the path \(a/b\to\infty\) evaluated on the displayed vector, with \(a\) read modulo \(b\). For \(0<a<b\) and coprime \(a,b\), the ordinary continued fraction has denominator sequence \(q_{-1}=0,q_0=1,\ldots,q_t=b\). Traversing successive convergents gives
\[
 S_\epsilon(a,b)=M_\epsilon(0,1)+
 \sum_{\substack{1\le j\le t\\j\ \mathrm{odd}}}-M_\epsilon(q_j,q_{j-1})+
 \sum_{\substack{1\le j\le t\\j\ \mathrm{even}}}M_\epsilon(q_{j-1},q_j).
\]
Set \(S_\epsilon(0,1)=M_\epsilon(0,1)\). Fourier expansion and the Gauss-sum identity show that
\[
 \sum_{a\in(\Z/m)^\times}\psi^{-1}(a)S_{\psi(-1)}(a,m)
\]
is \(B(\psi)\) times a unit factor depending only on the sign (including the harmless orientation sign). This also identifies the field of the algebraic normalized value with a subfield of the character-value field. It suffices to prove the theorem for the symbol sums.

\section{A persistent nonconstant triple}
\begin{lemma}\label{lem:triple}
For each \(i\ge2\) and each sign \(\epsilon\), some unit \(a\) modulo \(3^i\) has
\[
 \big(S_\epsilon(a+j3^{i-1},3^i)\big)_{j=0,1,2}
\]
nonconstant over the integers. It may be chosen as one of \(1,2,5\) in a fixed priority order depending on \(i\bmod36\), except when \(i\equiv1\bmod36\), where \(a=3^{(i-3)/2}+1\) works for both signs.
\end{lemma}
\begin{proof}
For \(2\le i\le37\), the indices giving a constant triple for each fixed \(a\) are tabulated below. In both signs the three lists intersect only at \(37\); the moving \(a\) at \(37\) gives \((-5,4,4)\) for the positive sign and \((-1,0,-2)\) for the negative sign. The appendix reproduces the entire table.
\[
\begin{array}{c|l|l}
a&+&-\\\hline
1&10,19,28,37&3,8,10,12,17,19,21,26,28,30,35,37\\
2&10,19,28,37&10,19,28,37\\
5&5,14,18,33,37&8,30,37
\end{array}
\]

For clarity we give the parabolic calculation in the generality needed later. Write \(j/3^s=b/c\) in lowest terms, including \(0/1\), with \(s\ge1\). Put \(z=j/3^s+a/3^i\) and choose \(\gamma\in\mathrm{SL}_2(\Z)\) whose first column is \((b,c)^{\mathsf T}\) and whose lower right entry is \(d\). Then
\[
 \gamma^{-1}z=-d/c-\frac{3^i}{c^2a}.
\]
If \(a\in\{1,2,5\}\), the change for \(i\mapsto i+36\) is an integer multiple of 19 as soon as \(i\ge2s\), since \(c\mid 3^s\) and \(19\cdot 2\cdot 5\mid 3^{36}-1\). Conjugating the corresponding translation by \(\gamma\) gives an element of \(\Gamma(19)\). The modular symbol from \(z\) to the fixed cusp \(b/c\) is unchanged; adding the constant path \(b/c\to\infty\) gives equality for the symbols in question. The same statement holds for the signed projections, since reflection preserves the congruence group.

For the moving \(a=u+1\), with \(u=3^{(i-3)/2}\), we have \(3^i=27u^2\) and
\[
 \gamma^{-1}z=-d/c-\frac{27(u-1)}{c^2}-\frac{27}{c^2(u+1)}.
\]
Put \(u'=3^{18}u\). For \(i\ge8s+9\), the difference \(\Delta u=u'-u\) is divisible by \(19\,3^{4s+3}\). An integer translation divisible by 19 removes the change in the middle term. The fixed cusp \(w=-d/c-27(u-1)/c^2\) has reduced denominator \(C\) dividing \(c^2\). Use a new integral matrix of determinant one taking \(\infty\) to \(w\). In its inverse coordinate, the remaining change is \(c^2\Delta u/(27C^2)\), again an integer multiple of 19. Both translations act by conjugates in \(\Gamma(19)\), so the signed path integrals are unchanged. This applies to \(s=1\) starting at \(i=37\). It proves the periodicity needed for both parts of the table and the moving case.
\end{proof}

\section{A finite collection of norms}
Fix \(p\nmid 2\cdot3\cdot19\) and set
\[
 s=v_3(p^2-1),\quad n=i-1,\quad
 e=\min(n,s),\quad h=3^{n-e},\quad m=3^e.
\]
The integer \(g=4\) generates the principal-unit subgroup of \((\Z/3^i)^\times\). Put \(b_k=S_\epsilon(g^k,3^i)\), \(\epsilon=\psi(-1)\), and \(\xi=\psi^{-1}(g)\), a primitive \(3^n\)-th root. The symbol sum is \(2\sum_{k=0}^{3^n-1}b_k\xi^k\), by pairing \(a\) with \(-a\).

At any prime in question, the reduction of \(\xi\) still has order \(3^n\). Over \(\F_{p^2}\) it has degree \(h\), since \(v_3(p^{2d}-1)=s+v_3(d)\); its \(h\)-th power belongs to \(\F_{p^2}\). Thus if the symbol sum vanishes upon reduction, every column satisfies
\begin{equation}\label{eq:column}
 \sum_{j=0}^{m-1} b_{k+jh}(\overline{\xi}^{\,h})^j=0
 \qquad(0\le k<h).
\end{equation}
Choose the column containing the \(a\) from Lemma~\ref{lem:triple} up to sign. Since \(g^{3^{n-1}}\) generates the order-three subgroup, the column includes the nonconstant triple with index separation \(m/3\), up to simultaneous sign and cyclic permutation. Its coefficient polynomial is not divisible by
\(\Phi_m(X)=1+X^{m/3}+X^{2m/3}\): among polynomials of degree less than \(m\), divisibility is precisely equality of the three coefficients in each residue class modulo \(m/3\). The absolute norm of the column evaluated at a primitive \(m\)-th root is therefore a positive integer, and \eqref{eq:column} requires that \(p\) divide it. Rotating the column, permuting its indices by a unit modulo \(m\), or changing the common sign does not change the absolute norm.

For fixed \(s\) and \(i\ge8s+9\) one has \(m=3^s\). The subgroup generated by \(g^h\) consists of \(1+3^{i-s}t\) with \(t\) read modulo \(3^s\), and \(g^h\) corresponds to a unit \(t\). Because \(2(i-s)\ge i\), multiplication within this subgroup is addition of \(t\). Upon rotating and permuting indices the chosen column is
\[
  \big(S_\epsilon(a+j3^{i-s},3^i)\big)_{0\le j<3^s},
\]
up to common sign. The parabolic computation in the proof of Lemma~\ref{lem:triple} applies now to each \(j/3^s\), making this column periodic in \(i\) with period 36. For lower \(i\), take one norm for each \(i\) and sign using \eqref{eq:column}; for higher \(i\), take one per residue class and sign. Thus for a fixed \(s\) there are \(O(s+1)\) possible norms, with all representatives using \(i\le8s+44\).

A continued fraction with denominator at most \(3^i\) has length \(O(i+1)\): the denominator sequence at least doubles every two steps. Each symbol is therefore \(O(s+1)\) for these representatives. The log of each absolute norm is \(O(3^s(s+1))\), by applying the triangle inequality to each conjugate, whose modulus is at most \(3^s O(s+1)\). For any fixed $s\ge1$, an exceptional prime satisfies $p\equiv\pm1\pmod{3^s}$ and thus $\log p\gg s+1$ (with the already excluded small primes omitted). Each such prime divides the product of the $O(s+1)$ norms for that $s$, whose logarithm is $O(3^s(s+1)^2)$. The number of distinct exceptional primes at this level is therefore $O(3^s(s+1))$. Summing the geometric progression gives $O(3^S(S+1))$ exceptional primes with $s\le S$. For $s>S$, apply the Brun--Titchmarsh inequality \cite[Corollary~2]{MV} in the two reduced classes $\pm1$ modulo $q=3^{S+1}$. Since $\varphi(q)=2q/3$, the count is $O(x/[q\log(x/q)])$ for $q<x$. For sufficiently large $x$, choose $S$ so that $3^S\asymp\sqrt{x}/\log x$. Then $S+1\ll\log x$ and $\log(x/q)\gg\log x$. Both terms are $O(\sqrt{x})$. Adding the finitely many excluded primes proves the theorem.

\appendix
\section{Exact finite certificate}
The following Python code uses only integer arithmetic. It checks the displayed vectors, the rank assertion, and the triples used in the proof.
\begin{verbatim}
V = (
  (-2,0,-6,-6,-3,3,6,0,0,6,6,0,0,6,3,-3,-6,-6,0,2),
  (0,0,0,0,-1,-1,0,0,0,0,0,0,0,0,1,1,0,0,0,0)
)
def coord(c,d):
    c,d = c%19,d%19
    return c*pow(d,-1,19)%19 if d else 19
def row(*terms):
    r = [0]*20
    for a,b,v in terms: r[coord(a,b)] += v
    return r
def rank(rows,p):
    R = [[x%p for x in r] for r in rows]
    k = 0
    for j in range(20):
        i = next((i for i in range(k,len(R)) if R[i][j]),None)
        if i is None: continue
        R[i],R[k] = R[k],R[i]
        u = pow(R[k][j],-1,p)
        R[k] = [u*x%p for x in R[k]]
        for i in range(k+1,len(R)):
            a = R[i][j]
            R[i] = [(x-a*y)%p for x,y in zip(R[i],R[k])]
        k += 1
    return k
def S(a,b,v):
    a %= b
    result = v[0]
    r,q,j = 0,1,1
    while a:
        c,b,a = b//a,a,b%a
        r,q = q,c*q+r
        result += -v[coord(q,r)] if j%2 else v[coord(r,q)]
        j += 1
    return result
for e,v in zip((1,-1),V):
    R = [row((0,1,3),(2,1,-1))]
    for c,d in [(c,1) for c in range(19)]+[(1,0)]:
        R.extend((row((c,d,1),(d,-c,1)),
                  row((c,d,1),(d,-c-d,1),(-c-d,c,1)),
                  row((-c,d,1),(c,d,-e))))
    assert all(sum(x*y for x,y in zip(r,v)) == 0 for r in R)
    assert rank(R,5) == 19
    def triple(a,i):
        return [S(a+j*3**(i-1),3**i,v) for j in range(3)]
    for a in (1,2,5):
        print(e,a,[i for i in range(2,38)
                   if len(set(triple(a,i))) == 1])
    print(e,triple(3**17+1,37))
\end{verbatim}

\par\medskip
AI assistance was used.
\end{document}